\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,booktabs,tikz}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=150mm,textheight=232mm,centering,headsep=16pt]{geometry}
\definecolor{linkblue}{RGB}{0,55,180}
\usepackage[unicode,colorlinks=true,linkcolor=linkblue,citecolor=linkblue,
  urlcolor=linkblue,pdfauthor={Wanfang Chen and Jiabao Yang},
  pdftitle={The codegree-squared density of the tetrahedron minus an edge}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{checklemma}[theorem]{Computational Lemma}
\crefname{checklemma}{Computational Lemma}{Computational Lemmas}
\Crefname{checklemma}{Computational Lemma}{Computational Lemmas}
\numberwithin{equation}{section}
\let\originaleqref\eqref
\renewcommand{\eqref}[1]{\textcolor{linkblue}{\originaleqref{#1}}}
\makeatletter
\g@addto@macro\@citestyle{\color{linkblue}}
\makeatother

\newcommand{\Km}{K_4^{3-}}
\newcommand{\co}{\operatorname{co}_2}
\newcommand{\exco}{\operatorname{exco}_2}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\w}{\boldsymbol{w}}
\newcommand{\xs}{\boldsymbol{x}}
\newcommand{\Gm}{\Gamma}
\newcommand{\del}{\delta}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\hexref}[1]{\mbox{\href{https://hexagonmath.org/#1}{Hexagon:\nolinkurl{#1}}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}}
\allowdisplaybreaks[1]
\title[The codegree-squared density of $\Km$]%
  {The codegree-squared density of the\\ tetrahedron minus an edge}
\author{Wanfang Chen}
\author{Jiabao Yang}
\date{}

\begin{document}
\begin{abstract}
Let $G$ be an $n$-vertex $3$-graph in which every four vertices span at most two edges.
We prove that
\[
 \sum_{\{x,y\}\in\binom{V(G)}2} d_G(x,y)^2\le\frac{2}{43}(n^4-n).
\]
The iterated construction of Frankl and F\"uredi attains equality when $n$ is a power of six.
Thus the tetrahedron minus an edge has codegree-squared density $\sigma(\Km)=4/43$,
as conjectured by Balogh, Clemen and Lidick\'y.
We partition a hypothetical counterexample into six parts and show that
imposing this construction between the parts cannot decrease the weighted
sum. Both steps use integer certificates.
\end{abstract}
\maketitle

\section{Introduction}

For a $3$-uniform hypergraph $G$, or $3$-graph for short, the \emph{codegree}
$d_G(x,y)$ of a pair $\{x,y\}$ is the number of edges containing it.
Let $\Km$ denote the $3$-graph obtained from the complete $3$-graph $K_4^3$ by deleting one edge.
A $3$-graph is $\Km$-free if and only if every four vertices span at most two edges.
For such a graph, let $N_2(G)$ count the four-sets spanning exactly two edges.
Then
\begin{equation}\label{eq:count}
 \co(G):=\sum_{\{x,y\}\in\binom{V(G)}2}d_G(x,y)^2=3|E(G)|+2N_2(G).
\end{equation}
Indeed, $d^2=d+2\binom d2$. Each edge contributes three to the sum of the
codegrees. Each four-set counted by $N_2(G)$ gives a unique pair of edges
sharing two vertices, and conversely.

Balogh, Clemen and Lidick\'y~\cite{BCLsurvey,BCLtetra} initiated the study of
Tur\'an problems for the sum of squared codegrees.
For a family $\mathcal F$ of $3$-graphs, write $\exco(n,\mathcal F)$ for the
maximum of $\co(G)$ over all $\mathcal F$-free $3$-graphs $G$ on $n$ vertices.
Following~\cite{BCLsurvey}, define the \emph{codegree-squared density} by
\begin{equation}\label{eq:density}
 \sigma(\mathcal F)=\limsup_{n\to\infty}
 \frac{\exco(n,\mathcal F)}{\binom n2(n-2)^2}.
\end{equation}
The limit exists by~\cite{BCLtetra}. For a single forbidden graph $H$ we
write $\exco(n,H)$ and $\sigma(H)$.
Balogh, Clemen and Lidick\'y~\cite{BCLtetra} proved that $\sigma(K_4^3)=1/3$.
For the tetrahedron minus an edge, they conjectured that $\sigma(\Km)=4/43$
\cite[Conjecture 3.2]{BCLsurvey}.

We prove their conjecture and give a sharp bound for infinitely many values of $n$.

\begin{theorem}\label{thm:main}
For every integer $n\ge1$,
\begin{equation}\label{eq:finite}
 \exco(n,\Km)\le\frac{2}{43}(n^4-n).
\end{equation}
Equality holds whenever $n$ is a power of six. Moreover, $\sigma(\Km)=4/43$.
\end{theorem}

Equality in~\eqref{eq:finite} comes from a construction of Frankl and
F\"uredi~\cite{FF}. It starts with a $3$-graph $S_6$ on six
vertices in which each pair lies in two edges and each four-set spans two edges.
Divide the vertices into six equal parts indexed by $V(S_6)$. For each edge of $S_6$,
take all triples meeting its three parts. Repeat the construction inside each part.
The edge density tends to $2/7$. Balogh, Lidick\'y, Pfender and Volec~\cite[Theorems 1.1 and 1.5]{BLPV}
proved that $\pi(\Km)=2/7$ and established a stability theorem.
Jeong, Park and Yang~\cite[Theorem 1.1]{JPY} gave a second proof of the density bound.

For a sequence of $\Km$-free $3$-graphs with edge density tending to $2/7$,
stability gives $N_2(G)/\binom n4\to24/43$~\cite[Section 9.6]{BLPV}.
By~\eqref{eq:count}, the normalized sum of squared codegrees then tends to
$(24/43)/6=4/43$. The difficulty is to rule out a graph with fewer edges
but more four-sets spanning two edges.

To see the gap, fix an edge $xyz$. No vertex can complete two of its pairs
to edges, since this would give a copy of $\Km$. Hence
\begin{equation}\label{eq:disjoint}
 \co(G)=\sum_{xyz\in E(G)}\big(d_G(x,y)+d_G(y,z)+d_G(z,x)\big)\le n|E(G)|.
\end{equation}
With the ordinary density bound, this gives only
$\sigma(\Km)\le(2/7)/3=2/21>4/43$.
The upper bound $0.09306286$ in~\cite[Section 3.9]{BCLsurvey} was
improved to $0.093058$ in~\cite[Table 2]{LV}, compared with $4/43=0.09302325\ldots$.

To close this gap, we use the six-part partition method of Balogh, Lidick\'y, Pfender and
Volec~\cite[Sections 6--7]{BLPV}. The key is to compare two graphs on the
\emph{same} partition. We keep all edges within parts and replace the triples
meeting several parts by those prescribed by $S_6$. Four-sets inside one part
then cancel from the comparison. Related comparisons for tight cycles and
tight cycles minus one edge appear in~\cite{BDHLZ,DLPV}.
In particular, Dvo\v r\'ak, Lidick\'y, Pfender and Volec~\cite{DLPV} proved
the density $1/13$ when both $\Km$ and the tight five-cycle $C_5$ are forbidden.
Here a copy of $C_5$ determines a partial coloring.

In \cref{sec:weights} we pass to vertex weights. Maximizing over these weights
gives the same constraint at every vertex. We then state two propositions.
The first finds a partition with many of the prescribed edges. The second
shows that for a partition maximizing their total weight, the replacement
cannot decrease the objective. In \cref{sec:recursion} we deduce \cref{thm:main}
by applying the weighted bound recursively inside the parts.

The two propositions use flag products~\cite{Raz}. Following Wang~\cite[Sections 2--4]{Wang},
we sample with replacement and use integer vectors to verify the inequalities.
We explain the products in \cref{sec:flags}, prove the two propositions in
\cref{sec:first,sec:second}, and verify the certificates in \cref{sec:verification}.
All terminating decimals in the proof denote exact rational numbers.

\section{Weighted \texorpdfstring{$3$}{3}-graphs and two key propositions}\label{sec:weights}

We first express the normalized sum in~\eqref{eq:count} as a probability. This lets us
vary the weight of a single vertex and compare a graph with a blow-up
without rounding the part sizes.

\subsection{The weighted problem}
Let $G$ be a finite $\Km$-free $3$-graph with nonnegative vertex weights
$\w=(w_v)_{v\in V(G)}$ summing to one. We discard vertices of weight zero.
Let $X_1,X_2,\ldots$ be independent samples with $\Prob(X_i=v)=w_v$.
A triple of positions $t=\{i,j,k\}$ is an edge if $X_i,X_j,X_k$ are distinct
and form an edge of $G$. Write $E_t$ or $E_{ijk}$ for its indicator. Set
$h=h(G,\w)=\E E_{123}$ and
\begin{equation}\label{eq:q}
 q=q(G,\w)=\E[E_{123}E_{124}]
   =\sum_{x\ne y} w_xw_y\left(\sum_{z:\,xyz\in E(G)}w_z\right)^2 .
\end{equation}
The sum is over ordered pairs. In particular, for uniform weights on $n$ vertices,
\begin{equation}\label{eq:uniform}
 q=\frac1{n^4}\sum_{x\ne y}d_G(x,y)^2=\frac{2\co(G)}{n^4}.
\end{equation}

For a set $A$ of positions, let $e(A)$ be its number of edges.
When $|A|=4$, put $D(A)=\ind_{\{e(A)=2\}}$.
Even with repetitions we have $e(A)\le2$. Indeed, if two positions have the
same value, an edge must omit one of them. Thus the six possible pairs of
edges on $A$ are mutually exclusive, and each has probability $q$ by~\eqref{eq:q}.
It follows that
\begin{equation}\label{eq:D}
 \E D(A)=\binom42 q=6q.
\end{equation}

We will use the ordinary Tur\'an density bound both on $G$ and inside its parts.

\begin{lemma}\label{lem:h}
Every weighted $\Km$-free $3$-graph satisfies $h\le2/7$.
\end{lemma}
\begin{proof}
Sample $m$ positions. The resulting $3$-graph is $\Km$-free and its expected
number of edges is $\binom m3 h$. Thus
\[
 h\le\frac{\operatorname{ex}(m,\Km)}{\binom m3}\longrightarrow\frac27 ,
\]
where $\operatorname{ex}(m,\Km)$ is the maximum number of edges in a $\Km$-free
$3$-graph on $m$ vertices. The limit follows from~\cite[Theorem 1.1]{BLPV}
or~\cite[Theorem 1.1]{JPY}.
\end{proof}

In \cref{sec:recursion} we will use the following weighted bound to recover
the finite correction in~\eqref{eq:finite}.

\begin{theorem}\label{thm:weighted}
Every finite weighted $\Km$-free $3$-graph satisfies $q(G,\w)\le 4/43$.
\end{theorem}

Suppose that \cref{thm:weighted} fails. Choose a counterexample with as few
vertices of positive weight as possible. On this graph maximize $q$ over
all nonnegative weights summing to one. The maximum exists by compactness,
and all its weights are positive by minimality. Fix this $(G,\w)$.

For a vertex $v$ let $D_v=\E[D(\{1,2,3,4\})\mid X_1=v]$.
The expectation in~\eqref{eq:D} is a homogeneous polynomial of degree four
in the weights. Differentiating with respect to $w_v$ fixes one of the four
positions at $v$. By symmetry each position contributes $D_v$, even for
samples with repeated values. Moving a small amount of weight from $u$ to
$v$ in either direction is feasible. Hence at the maximum,
\[
 0=\left(\frac{\partial}{\partial w_v}-\frac{\partial}{\partial w_u}\right)
   \E D(\{1,2,3,4\})=4(D_v-D_u).
\]
Averaging over $u$ and using~\eqref{eq:D} gives the vertex condition
\begin{equation}\label{eq:stationarity}
 D_v=\sum_u w_u D_u=6q>\frac{24}{43}\qquad(v\in V(G)).
\end{equation}

\subsection{The six-part partition}
To reduce the problem to smaller graphs, we partition $V(G)$ into six classes.
We use the labeling of $S_6$ in~\cite[Section 3.9]{BCLsurvey}. Its vertices
are the six colors $[6]=\{1,\ldots,6\}$, and we write $ijk$ for $\{i,j,k\}$.
Then
\begin{equation}\label{eq:S}
 E(S_6)=\{123,234,345,451,512,136,246,356,256,146\}.
\end{equation}
Each pair lies in two edges, as one sees by checking $12$, $13$ and $16$
and rotating the first five labels. Thus each vertex lies in five edges.
Deleting any two vertices leaves $10-(5+5-2)=2$ edges.

Write $S_6(i,j,k)$ for the edge indicator, with value zero for repeated colors.
For a coloring $\chi\colon V(G)\to[6]$, let
\begin{equation}\label{eq:colors}
 Z_{ijk}=S_6(\chi(X_i),\chi(X_j),\chi(X_k)),\qquad
 J_{ijk}=\ind_{\{\chi(X_i)=\chi(X_j)=\chi(X_k)\}} .
\end{equation}
An edge is \emph{good} if its colors form an edge of $S_6$. Write
$g(\chi)=\E[E_{123} Z_{123}]$ for the probability of sampling a good edge.

Let $M=M(G,\chi)$ agree with $G$ inside each color class and use $S_6$ for all
other triples. In the notation of~\eqref{eq:colors}, its edge indicator is
\begin{equation}\label{eq:M}
 E_t(M)=J_t E_t+Z_t .
\end{equation}
A triple on which $G$ and $M$ differ is a \emph{defect}.
The graph $M$ is $\Km$-free. Four vertices of one color use the rule for $G$,
and four of distinct colors use the rule for $S_6$. The remaining color
multiplicities $3+1$, $2+2$ and $2+1+1$ allow at most one, zero and two edges,
respectively.

Our first proposition uses the vertex condition~\eqref{eq:stationarity}
to find a coloring with many good edges.

\begin{proposition}\label{prop:find}
The minimal counterexample satisfies $h>0.284$ and $6q<0.5588$.
It admits a coloring $\chi$ with $g(\chi)>0.263$.
\end{proposition}

For such a coloring, the next proposition shows that correcting the defects
by~\eqref{eq:M} cannot decrease $q$ if $g$ is locally maximal.

\begin{proposition}\label{prop:compare}
Let $(G,\w)$ be a weighted $\Km$-free $3$-graph with $h\ge0.284$ and
$24/43\le D_v\le0.5588$ for every vertex $v$.
If $g(\chi)\ge0.263$ and changing the color of any one vertex cannot increase $g$, then
\begin{equation}\label{eq:compare}
 q(G,\w)-q(M,\w)\le-10^{-4}\Prob(\text{six sampled positions contain a defect}).
\end{equation}
\end{proposition}

We defer the proofs of \cref{prop:find,prop:compare} to \cref{sec:first,sec:second},
respectively.

\section{Proof of the main theorem}\label{sec:recursion}

Assume \cref{prop:find,prop:compare}. In $M$, a pair of edges sharing two
vertices either lies in one part or has both edges prescribed by $S_6$.
The next lemma bounds the contribution from $S_6$, leaving a fraction $x_i^4$
of the total bound for each part of weight $x_i$.

\begin{lemma}\label{lem:template}
For nonnegative weights $\xs=(x_i)_{i\in[6]}$ with $\sum_i x_i=1$,
\begin{equation}\label{eq:template}
 q(S_6,\xs)\le\frac4{43}\left(1-\sum_i x_i^4\right).
\end{equation}
\end{lemma}
\begin{proof}
Write $h=h(S_6,\xs)$, $q=q(S_6,\xs)$ and $d_{ij}=\sum_k x_k S_6(i,j,k)$.
For each edge $ijk$ the three pairs have disjoint neighborhoods, as in~\eqref{eq:disjoint}.
Each neighborhood has size two by~\eqref{eq:S}, so together they cover all
six colors. Thus $d_{ij}+d_{jk}+d_{ki}=1$ on every edge. By~\eqref{eq:q},
\[
 3q=\sum_{i,j,k}x_i x_j x_k S_6(i,j,k)(d_{ij}+d_{jk}+d_{ki})=h.
\]
Put $P=\sum_{i\ne j}x_i x_j=1-\sum_i x_i^2$. Cauchy--Schwarz gives
\begin{equation}\label{eq:pair}
 9q^2=h^2=\left(\sum_{i\ne j}x_i x_j d_{ij}\right)^2
 \le P\sum_{i\ne j}x_i x_j d_{ij}^2=Pq .
\end{equation}

It remains to compare $P$ with $1-\sum_i x_i^4$.
Let $b_i=x_i(1-x_i)$, so that $\sum_i b_i=P$. Since
$b_i-b_j=(x_i-x_j)(1-x_i-x_j)$, we have
\[
 6\sum_i b_i x_i-P
 =\sum_{i<j}(b_i-b_j)(x_i-x_j)
 =\sum_{i<j}(x_i-x_j)^2(1-x_i-x_j)\ge0.
\]
If $P=0$, both sides of~\eqref{eq:template} vanish.
Otherwise the $b_i$-weighted mean $r=\sum_i b_i x_i/P$ is at least $1/6$.
The weighted mean of $x_i^2$ is at least $r^2$, so
\[
 \frac{1-\sum_i x_i^4}{P}
 =\frac{\sum_i b_i(1+x_i+x_i^2)}{P}
 \ge 1+r+r^2\ge 1+\frac16+\frac1{36}=\frac{43}{36}.
\]
Together with~\eqref{eq:pair} this gives
$q\le P/9\le(4/43)(1-\sum_i x_i^4)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:weighted}]
Take the minimal counterexample from \cref{sec:weights} and choose $\chi$
maximizing $g$. By \cref{prop:find}, $g(\chi)>0.263$ and $h>0.284$.
Also $24/43<D_v=6q<0.5588$ by~\eqref{eq:stationarity} and \cref{prop:find}.
Thus \cref{prop:compare} applies, and~\eqref{eq:compare} gives $q(G,\w)\le q(M,\w)$.

Let $x_i$ be the weight of class $i$. For $x_i>0$, let $q_i$ be the value of
$q$ on that class after dividing its vertex weights by $x_i$.
Consider the shared pair $X_1,X_2$ in~\eqref{eq:q}.
If their colors differ, both edges in $M$ must come from $S_6$.
If both have color $i$, then $X_3,X_4$ must also have color $i$ for both
edges to occur. Hence~\eqref{eq:M} gives
\begin{equation}\label{eq:split}
 q(M,\w)=q(S_6,\xs)+\sum_{i:x_i>0}x_i^4 q_i .
\end{equation}
Since $g(\chi)>0$, at least three classes are nonempty. Each nonempty class
is therefore smaller than $G$, so $q_i\le4/43$ by minimality.
Using~\eqref{eq:template} from \cref{lem:template} in~\eqref{eq:split} gives
\[
 q(G,\w)\le q(M,\w)\le
 \frac4{43}\left(1-\sum_i x_i^4\right)+\frac4{43}\sum_i x_i^4=\frac4{43},
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
To recover the term $-n$ in~\eqref{eq:finite}, we iterate an arbitrary
weighted $\Km$-free $3$-graph $(G,\w)$. Put $s=\sum_v w_v^4$.
Start with one vertex of weight one.
At each step replace each vertex $v$ of $G$ by a copy of the previous graph
with all weights multiplied by $w_v$. Use $G$ to prescribe the triples
between copies. The four-set argument after~\eqref{eq:M} applies to any
$\Km$-free template, so every graph obtained this way is $\Km$-free.

Let $p_k$ denote its value of $q$ after $k$ steps. By the same split
as in~\eqref{eq:split} and by \cref{thm:weighted},
\begin{equation}\label{eq:iterate}
 p_0=0,\qquad p_{k+1}=q(G,\w)+s p_k,\qquad
 p_k=q(G,\w)\sum_{j=0}^{k-1}s^j\le\frac4{43}.
\end{equation}
For $s<1$ let $k\to\infty$ in~\eqref{eq:iterate} to obtain
\begin{equation}\label{eq:weightedfinite}
 q(G,\w)\le\frac4{43}(1-s).
\end{equation}
For $s=1$ both sides vanish. With uniform weights, $s=n^{-3}$, so
\eqref{eq:uniform} and~\eqref{eq:weightedfinite} give
\[
 \co(G)=\frac{n^4}2 q(G,\w)\le\frac{2n^4}{43}(1-n^{-3})
 =\frac2{43}(n^4-n).
\]

For $S_6$ with equal weights we have $q(S_6,\xs)=(5/6)(2/6)^2=5/54$
and $s=6^{-3}$. The graph after $k$ steps has $6^k$ vertices of equal weight,
and~\eqref{eq:iterate} gives
\begin{equation}\label{eq:power}
 p_k=\frac5{54}\,\frac{1-6^{-3k}}{1-6^{-3}}
 =\frac4{43}(1-6^{-3k}).
\end{equation}
For $n=6^k$, this gives equality in~\eqref{eq:finite} by~\eqref{eq:uniform}.

Finally, for arbitrary $n\ge4$, sample $n$ positions from the graph at step
$k$. By~\eqref{eq:D}, the expected number of four-sets spanning two edges
is $6\binom n4 p_k$. The sampled graph is $\Km$-free, so~\eqref{eq:count} gives
\[
 \frac{\exco(n,\Km)}{\binom n2(n-2)^2}
 \ge\frac{12\binom n4}{\binom n2(n-2)^2}\,p_k
 =\frac{n-3}{n-2}\,p_k .
\]
Let $k\to\infty$ in~\eqref{eq:power} and then let $n\to\infty$.
This lower bound and~\eqref{eq:finite} give $\sigma(\Km)=4/43$ in~\eqref{eq:density}.
\end{proof}

\section{Flag products}\label{sec:flags}

Both propositions follow from inequalities on small $3$-graphs. The first
uses seven positions, and the second uses six positions with colors.
We explain why the same averaging argument applies in both cases.

A \emph{host} $U$ is a $\Km$-free $3$-graph on $[m]=\{1,\ldots,m\}$,
with a color at each position in the second case. When we sample $U$ from
$(G,\w)$, the positions are distinct but their values $X_i$ may coincide.
All choices of positions below are uniform and independent of their values.

Fix $k$ such that $m-k=2t>0$. Choose $k$ positions as the \emph{root}.
The isomorphism class of the induced graph is its \emph{type}.
Fix a labeled representative of each type and choose an isomorphism from
the root to its representative uniformly at random. In the colored case
this means choosing a pair consisting of a bijection on the root and a
color permutation in $\Gm=\Aut(S_6)$ that together give the isomorphism.
Apply the color permutation to all $m$ positions. For an empty root this
just means choosing a uniform element of $\Gm$.

Split the remaining $2t$ positions uniformly into two sets of size $t$.
Each set together with the root induces a \emph{flag}. We keep the root
labels and all color names but forget the order of the added positions.
Both flags use the same root identification.
Assign a real vector $Y(F)$ to each flag $F$, with a common dimension for
each root type. For the two flags $F_1,F_2$, define
\begin{equation}\label{eq:phi}
 \Phi_{m,k}(U;Y)=\E_{\rm choices}\langle Y(F_1),Y(F_2)\rangle .
\end{equation}
Averaging over all identifications makes this quantity invariant under
relabeling the positions and under a simultaneous color permutation in $\Gm$.

A flag product can be negative on a fixed host. The next lemma lets us
drop it after taking expectations.

\begin{lemma}\label{lem:positive}
If $U$ is sampled independently from a weighted $3$-graph with a fixed
coloring when applicable, then $\E_U\Phi_{m,k}(U;Y)\ge0$.
\end{lemma}
\begin{proof}
Condition on the split of the positions, the values at the root and the
root identification. Write $\E_*$ for conditional expectation.
The two sets of extra positions still give independent samples with the
same law. Thus
\[
 \E_*\langle Y(F_1),Y(F_2)\rangle
 =\langle \E_*Y(F_1),\E_*Y(F_2)\rangle
 =\|\E_*Y(F_1)\|^2\ge0.
\]
Averaging over the choices in~\eqref{eq:phi} proves the claim.
\end{proof}

\section{A coloring from a tight five-cycle}\label{sec:first}

We prove \cref{prop:find}. A copy of the tight five-cycle determines a partial coloring of $G$. We use seven sampled positions to find a copy for which we can complete the coloring with $g(\chi)>0.263$.

\subsection{Choosing the five-cycle}
By~\eqref{eq:S}, the first five vertices of $S_6$ induce the tight cycle
$C_5$ with edges $123,234,345,451,512$. Its pairs have codegree one or two.
Those of codegree one form the link of $6$ in $S_6$, so every automorphism
of $C_5$ extends to $S_6$ by fixing $6$.

Suppose five sampled positions induce $C_5$. They give distinct vertices
since every pair lies in an edge. Label them $r_1,\ldots,r_5$ in cyclic
order. Give $x\in V(G)$ color $i\in[6]$ if
\begin{equation}\label{eq:rule}
 \ind_{\{x r_j r_\ell\in E(G)\}}=S_6(i,j,\ell)\qquad (1\le j<\ell\le5).
\end{equation}
Leave $x$ uncolored if no pattern fits. As \cref{fig:links} shows, the pattern for $6$ is a five-cycle. Each other pattern has three pairs and a unique isolated vertex, namely $i$. Thus the color is unique when it exists, and $r_i$ gets color $i$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  dot/.style={circle,draw=black!80,fill=white,inner sep=0pt,minimum size=15pt,
              font=\small,line width=.55pt},
  pair/.style={draw=blue!45!black,line width=1pt},
  every node/.style={font=\small}]
  \begin{scope}
    \foreach \i [count=\j from 0] in {1,3,5,2,4}
      \node[dot] (a\i) at ({90-72*\j}:1.02) {$\i$};
    \draw[pair] (a1)--(a3)--(a5)--(a2)--(a4)--(a1);
    \node at (0,-1.53) {Color $6$};
  \end{scope}
  \begin{scope}[xshift=5.35cm]
    \node[dot] (b1) at (0,1.02) {$1$};
    \node[dot] (b3) at (-1.45,.12) {$3$};
    \node[dot] (b2) at (-.56,-.83) {$2$};
    \node[dot] (b5) at (.56,-.83) {$5$};
    \node[dot] (b4) at (1.45,.12) {$4$};
    \draw[pair] (b3)--(b2)--(b5)--(b4);
    \node at (0,-1.53) {Color $1$};
  \end{scope}
\end{tikzpicture}
\caption{Two link patterns in~\eqref{eq:rule}. A line $j\ell$ means that
$xr_jr_\ell$ is an edge. Rotating the labels on the right by the cycle
$(1\,2\,3\,4\,5)$ gives the other four patterns.}\label{fig:links}
\end{figure}

We measure the uncolored weight, the imbalance of the classes and the missing edges through the root. Let $a_i$ be the weight of class $i$ and put
\begin{equation}\label{eq:balance}
 \del=1-\sum_i a_i,\qquad v=\sum_i(a_i-1/6)^2=\sum_i a_i^2-1/6+\del/3.
\end{equation}
For vertices $x,y$ of distinct assigned colors $i,j$, let
\begin{equation}\label{eq:missing}
 s_{xy}=\#\{\ell\in [5]:S_6(i,j,\ell)=1,\ xyr_\ell\notin E(G)\},\qquad
 u_{xy}=\big(1+\tfrac12 S_6(6,i,j)\big)s_{xy}.
\end{equation}
Set both to zero for all other pairs. A missing edge counts more when $S_6$ prescribes just one root completion. For independent samples $x,y$, define
\begin{equation}\label{eq:cost}
 u=\E_{x,y}u_{xy},\qquad F=0.73\del+1.03u+0.71v.
\end{equation}
Relabeling the root only permutes the colors by an automorphism of $S_6$ fixing $6$, so $F$ is unchanged. We will show that some completion loses at most $1/126+F$ of the edge density.

To find a root of small cost, we use five of seven positions for the root
and the other two to estimate $F$. On a host $U$ with position set $[7]$, put
\begin{equation}\label{eq:seven-averages}
 q_U=\frac1{6\binom74}\sum_{|A|=4}D(A),\qquad
 h_U=\frac{e([7])}{35},\qquad L(U)=\frac{2/7-h_U}{10}.
\end{equation}
To use the vertex condition~\eqref{eq:stationarity}, choose a uniform four-set $A$ and a uniform $z\in A$. The four-set $B=\{z\}\cup([7]\setminus A)$ meets $A$ only at $z$. Set $j(B,z)=2e(B)+e(B\setminus\{z\})$ and define
\begin{equation}\label{eq:marked}
 R_j(U)=\frac1{215}\E_{A,z}
       \big[(43D(A)-24)\ind_{\{j(B,z)=j\}}\big]\qquad (j=0,2,3,4,5).
\end{equation}
Write $\mathcal R$ for this list in the given order.

For each five-set $T$ inducing $C_5$, use~\eqref{eq:rule} to color the two remaining positions $x,y$ whenever possible. Let $\widehat\del$ be the fraction left uncolored and let $I$ indicate that both receive the same color. Define
\begin{equation}\label{eq:root-test}
 \begin{aligned}
 \widehat F_T&=0.73\widehat\del+1.03u_{xy}+0.71(I-1/6+\widehat\del/3),\\
 B_5(U)&=\frac1{21}\sum_{T:\,U[T]\simeq C_5}(\widehat F_T-0.0128).
 \end{aligned}
\end{equation}
Given the sampled vertices on such a $T$, the two other samples are independent. Thus $\E I=\sum_i a_i^2$, $\E\widehat\del=\del$ and $\E u_{xy}=u$ under this conditioning. By~\eqref{eq:balance} and~\eqref{eq:cost},
\begin{equation}\label{eq:mean-cost}
 \E[\widehat F_T\mid (X_i)_{i\in T}]=F.
\end{equation}

\filbreak
The three rows of \cref{tab:seven} give bounds on $q$, $h$ and the cost of a root, respectively.\par\nopagebreak

\begin{checklemma}\label{cl:seven}
For each row of \cref{tab:seven}, the indicated file gives nonnegative multipliers $\lambda_i$ and vector tables $Y_k$ for $k=1,3,5$. With $\mathcal L$ and $b$ from that row, every seven-position host $U$ satisfies
\begin{equation}\label{eq:seven}
 q_U+\sum_i\lambda_i\mathcal L_i(U)
       +\sum_{k=1,3,5}\Phi_{7,k}(U;Y_k)\le b.
\end{equation}
\end{checklemma}
\begin{proof}
The integer calculations in \cref{sec:verification} and the supplement verify~\eqref{eq:seven} for all $8\,157$ representatives.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Certificates on seven positions. The first multiplier $\lambda_1$ refers to the first term after expanding $\mathcal R$ as in~\eqref{eq:marked}.}\label{tab:seven}
\begin{tabular}{@{}l l r r@{}}
\toprule
File in \texttt{seven/}&$\mathcal L$ in order&$\lambda_1$&$b$\\
\midrule
\texttt{upper.csv}&$\mathcal R,L$&$0.192770$&$0.093088173150$\\
\texttt{lower.csv}&$0.284-h_U,\mathcal R$&$0.071598$&$0.092966734001$\\
\texttt{miss3.csv}&$B_5,\mathcal R,L$&$0.054152$&$0.093019434042$\\
\bottomrule
\end{tabular}
\end{table}

We now average these inequalities over samples from the minimal counterexample.

\begin{lemma}\label{lem:root}
We have $6q<0.5588$ and $h>0.284$. Some copy of $C_5$ in $G$ has $F<0.0128$.
\end{lemma}
\begin{proof}
By~\eqref{eq:seven-averages} and~\eqref{eq:D}, $\E q_U=q$ and $\E h_U=h$. Thus $\E L=(2/7-h)/10\ge0$ by \cref{lem:h}. Given $X_z$, the samples on $A\setminus\{z\}$ and $B\setminus\{z\}$ are independent. Since $\E[D(A)\mid X_z]=6q$ by~\eqref{eq:stationarity}, \eqref{eq:marked} gives
\[
 \E R_j=\frac{43\cdot6q-24}{215}\Prob(j(B,z)=j)\ge0.
\]
The flag terms in~\eqref{eq:seven} have nonnegative means by \cref{lem:positive}. Thus the first row of \cref{tab:seven} gives $6q\le6\cdot0.093088173150<0.5588$. The other two give
\[
 \begin{aligned}
 q+0.071598(0.284-h)&\le0.092966734001<4/43<q,\\
 q+0.054152\,\E B_5&\le0.093019434042<4/43<q.
 \end{aligned}
\]
Hence $h>0.284$ and $\E B_5<0$. By~\eqref{eq:root-test} and~\eqref{eq:mean-cost}, this last inequality would be impossible if every copy of $C_5$ had $F\ge0.0128$.
\end{proof}

\subsection{Completing the coloring}
We give each uncolored vertex an independent uniform color and bound the expected loss $h-\E g(\chi)$.

\begin{proof}[Proof of \cref{prop:find}]
Fix a root as in \cref{lem:root}. Since all terms in~\eqref{eq:cost} are nonnegative,
\begin{equation}\label{eq:slack}
 v<0.0128/0.71<0.135^2,\qquad 2u<2(0.0128)/1.03<0.03.
\end{equation}

First consider edges within a single assigned class.
Write $b_i=a_i-1/6$. By~\eqref{eq:balance}, $\sum_i b_i=-\del$ and $\sum_i b_i^2=v$. Since $b_i\le\sqrt v$,
\[
 \sum_i a_i^3=\frac1{36}-\frac{\del}{12}+\frac v2+\sum_i b_i^3
 \le\frac1{36}+\left(\frac12+\sqrt v\right)v.
\]
Applying \cref{lem:h} inside each class and using~\eqref{eq:slack}, we bound the probability of these edges by
\begin{equation}\label{eq:mono}
 \frac27\sum_i a_i^3\le\frac1{126}+\frac27(1/2+0.135)v\le\frac1{126}+0.21v.
\end{equation}

Next consider edges whose vertices all have assigned colors, with at least two
colors present. We charge each such edge that is not good to missing edges
through the root. For a pair $x,y$ of distinct assigned colors $i,j$, let
\[
 m_{ij}=2-S_6(6,i,j),\qquad
 B_{ij}=\{\ell\in[6]\setminus\{i,j\}:S_6(i,j,\ell)=0\}.
\]
The pair $i,j$ has two completions in $S_6$, of which $m_{ij}$ are root colors. Thus $|B_{ij}|=2$. If the third vertex has assigned color $\ell$, give the pair $x,y$ charge
\begin{equation}\label{eq:charge}
 s_{xy}\left(\frac{\ind_{\{\ell\in\{i,j\}\}}}{m_{ij}}
                  +\frac{\ind_{\{\ell\in B_{ij}\}}}{2}\right).
\end{equation}
Give all other pairs zero charge. For each edge under consideration that is not good, the three charges sum to at least one.

Indeed, if the colors are $i,i,j$, each of the $m_{ij}$ root completions gives two possible triples, one through each $i,j$ pair. At least one is missing, since both together with the given edge would form a $\Km$. The total charge is at least $m_{ij}/m_{ij}=1$.

If the three colors are distinct, at least two root colors lie outside them. Each completes exactly two pairs, since the four colors span two edges in $S_6$ and the original three span none. Again at least one of the two triples is missing for each such root color. The charge is at least $2\cdot(1/2)=1$.

Average over all sampled triples, including nonedges. By symmetry the expected total charge is three times the mean charge on the first pair. For fixed $x,y$ as above, averaging~\eqref{eq:charge} over the third sample and multiplying by three gives
\[
 3s_{xy}\left(\frac{a_i+a_j}{m_{ij}}+\frac12\sum_{\ell\in B_{ij}}a_\ell\right)
 =u_{xy}\sum_\ell c_\ell a_\ell.
\]
List $i,j$ first, then the two colors of $B_{ij}$ and finally the two completions. By~\eqref{eq:missing}, the coefficients $(c_\ell)$ are
\[
 \begin{cases}
 (3/2,3/2,3/2,3/2,0,0)&\text{if }m_{ij}=2,\\
 (2,2,1,1,0,0)&\text{if }m_{ij}=1.
 \end{cases}
\]
Both lists have mean one and $\sum_\ell(c_\ell-1)^2\le4$. By Cauchy--Schwarz and~\eqref{eq:balance},
\[
 \sum_\ell c_\ell a_\ell=1-\del+\sum_\ell(c_\ell-1)b_\ell\le1+\sqrt{4v}=1+2\sqrt v.
\]
Average over $x,y$ and use $(2u-\sqrt v)^2\ge0$ and~\eqref{eq:slack}.
The loss is at most
\begin{equation}\label{eq:oth}
 (1+2\sqrt v)u\le u+2u^2+v/2\le1.03u+v/2.
\end{equation}

It remains to bound the loss from edges meeting an uncolored vertex.
For this we need a bound on $h_x=\Prob(xX_2X_3\in E(G))$ for every $x$.
Apply \cref{lem:h} to $(1-t)\w+t\delta_x$, where $\delta_x$ is the point mass at $x$. An edge uses at most one sample from $\delta_x$, so $(1-t)^3h+3t(1-t)^2h_x\le2/7$. With $t=1/25$, \cref{lem:root} gives
\begin{equation}\label{eq:link-bound}
 h_x\le\frac{2/7-(1-t)^3h}{3t(1-t)^2}
 <\frac{2/7-(24/25)^3\cdot0.284}{3(1/25)(24/25)^2}<0.312.
\end{equation}
Charge $2/3$ to each initially uncolored vertex of the edge. Two charges cover the full loss. With just one uncolored vertex and two distinct assigned colors, the probability of a good edge is $2/6$, so the expected loss is $2/3$. If the two assigned colors agree, charge an extra $1/3$.

The link of $x$ is triangle-free, since a triangle together with $x$ would give a $\Km$. By Mantel's theorem applied to blow-ups of this link, the probability that the other two samples form a link edge within class $i$ is at most $a_i^2/2$. Summing over the three possible positions of $x$ and using~\eqref{eq:link-bound}, \eqref{eq:balance} and~\eqref{eq:slack}, we bound this loss by
\begin{equation}\label{eq:un}
 3\del\left(\frac23\cdot0.312+\frac13\sum_i\frac{a_i^2}{2}\right)
 \le\del\left(0.624+\frac{1/6+0.135^2}{2}\right)\le0.73\del.
\end{equation}

Adding~\eqref{eq:mono}, \eqref{eq:oth} and~\eqref{eq:un} and using~\eqref{eq:cost}, we get
\[
 h-\E g(\chi)\le \frac1{126}+0.21v+1.03u+\frac v2+0.73\del=\frac1{126}+F.
\]
Hence some completion satisfies
\[
 g(\chi)\ge h-\frac1{126}-F>0.284-\frac1{126}-0.0128>0.263.\qedhere
\]
\end{proof}

\section{Comparison on six colored positions}\label{sec:second}

To prove \cref{prop:compare}, fix $G$, $\w$ and $\chi$ as in its statement.
We choose each term in the comparison to vanish whenever $G$ and $M$
agree on the six sampled positions.

On a host $U$ with positions $[6]$, let $D_G(A)$ and $D_M(A)$ be the
two-edge indicators on $A$ before and after applying~\eqref{eq:M}.
This rule commutes with sampling, since a triple with a repeated vertex has $E_t=Z_t=0$.
By~\eqref{eq:D} and $6\binom64=90$, we have
\begin{equation}\label{eq:W}
 W(U):=\frac1{90}\sum_{|A|=4}\big(D_G(A)-D_M(A)\big),
 \qquad \E W=q(G,\w)-q(M,\w).
\end{equation}

We bound $\E W$ using two families of terms with nonnegative expectations.
The first comes from the local maximality of $g$ under single-vertex recolorings.
Fix a four-set $A$, mark a position $z\in A$ and write $\{u,v\}=[6]\setminus A$.
Put $c_i=\chi(X_i)$. If we change $c_z$ to $a\ne c_z$, the loss in the
indicator of a good edge on $zuv$ is
\[
 \Delta_a=E_{zuv}\big(Z_{zuv}-S_6(a,c_u,c_v)\big).
\]
Recoloring a vertex $x$ to $a$ gives a coloring $\chi^{x\to a}$.
Only edges containing $x$ can change status. Each uses $x$ in exactly
one of the three positions, so
\begin{equation}\label{eq:change}
 0\le g(\chi)-g(\chi^{x\to a})
   =3w_x\,\E[\Delta_a\mid X_z=x]\qquad(a\ne\chi(x)).
\end{equation}

Let $\tau(A,z,a)$ be the isomorphism type of the colored graph on $A$ with
mark $z$ and proposed color $a$. An isomorphism preserves the mark and
applies the same element of $\Gm$ to the four colors and to $a$.
We use the $226$ types in which $A$ contains a defect. The defect need
not contain $z$. For each such type $\tau$, average over the $4\binom64=60$
marked four-sets to obtain
\begin{equation}\label{eq:recolor}
 C_\tau(U)=\frac1{60}
       \sum_{\substack{|A|=4\\ z\in A}}
       \ \sum_{\substack{a\ne c_z\\ \tau(A,z,a)=\tau}}\Delta_a,
 \qquad \E C_\tau\ge0.
\end{equation}
Indeed, the values on $A$ determine which colors enter the inner sum.
The two remaining samples are independent of these values, so each term
has conditional mean $\E[\Delta_a\mid X_z]\ge0$ by~\eqref{eq:change}.

For the second family, we condition on the three positions of a defect.
Fix a triple $t$ and let $s=[6]\setminus t$.
Let $P_d(t)$ indicate a defect of kind $d$ on $t$.
In order, the three kinds are a missing edge prescribed by $S_6$, an edge
with three distinct colors that do not form an edge of $S_6$, and an edge
with exactly two colors.

Given the values on $t$, the values on $s$ are independent samples from
$\w$. Start a list $T(t)$ with the four entries
\begin{equation}\label{eq:fourtests}
 E_s Z_s-0.263,\qquad E_s-0.284,\qquad J_s(2/7-E_s),\qquad 2/7-E_s.
\end{equation}
Write $x_i$ for the weight of class $i$ and, when $x_i>0$, let $h_i$ be
its normalized edge density. The conditional means in~\eqref{eq:fourtests}
are
\[
 g(\chi)-0.263,\qquad h-0.284,\qquad
 \sum_{i:x_i>0}x_i^3(2/7-h_i),\qquad 2/7-h.
\]
The first two are nonnegative by hypothesis. The last two are nonnegative
by \cref{lem:h} applied to each nonempty class and to $G$.

For $z\in t$, put $z$ in $t_0$ if the other two positions have the same
color, and in $t_1$ otherwise. To complete $T(t)$, append the two sums
on the left ($b=0,1$) followed by the two on the right ($b=0,1$).
\[
 \sum_{z\in t_b}\big(D_G(s\cup\{z\})-24/43\big),
 \qquad
 \sum_{z\in t_b}\big(0.5588-D_G(s\cup\{z\})\big).
\]
These four sums also have nonnegative conditional means, since
\[
 \frac{24}{43}\le D_{X_z}
 =\E\big[D_G(s\cup\{z\})\mid (X_i)_{i\in t}\big]\le0.5588.
\]
Since the conditioning fixes $P_d(t)$, we obtain the coordinatewise bounds
\begin{equation}\label{eq:tests}
 T_d(U):=\frac1{20}\sum_{|t|=3}P_d(t)\,T(t),
 \qquad \E T_d\ge0\qquad(d=1,2,3).
\end{equation}

We now combine the two families. Let $\mathcal L'$ list the $226$ terms
in~\eqref{eq:recolor} followed by
the $3\cdot8=24$ coordinates in~\eqref{eq:tests}. Let $B(U)$ indicate
that $U$ contains a defect. The next inequality gives a strictly negative
upper bound whenever $B(U)=1$.

\begin{checklemma}\label{cl:six}
The file \texttt{six/colors.csv} specifies nonnegative multipliers $\mu_i$
and vector tables $Y_k$ such that every colored six-position host satisfies
\begin{equation}\label{eq:six}
 W(U)+\sum_i\mu_i\mathcal L'_i(U)+
      \sum_{k=0,2,4}\Phi_{6,k}(U;Y_k)
        \ \le\ -\frac{110\,261\,913}{10^{12}} B(U).
\end{equation}
\end{checklemma}
\begin{proof}
If $B(U)=0$, then $W(U)=0$ by~\eqref{eq:W}, the inner sums
in~\eqref{eq:recolor} are empty and all $P_d(t)$ in~\eqref{eq:tests}
vanish. Every flag without a defect has vector zero, so the flag products
also vanish. By \cref{tab:maxima} in \cref{sec:verification}, the maximum
of the left side of~\eqref{eq:six} over the $41\,178$ representatives
with $B(U)=1$ is
\[
 -\frac{15\,557\,267\,483}{141\,093\,750\,000\,000}
 <-\frac{110\,261\,913}{10^{12}}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{prop:compare}]
Take expectations in~\eqref{eq:six}. The terms in~\eqref{eq:recolor}
and~\eqref{eq:tests} have nonnegative expectations, as do the flag
products by \cref{lem:positive}. Thus~\eqref{eq:W} gives
\[
 q(G,\w)-q(M,\w)=\E W
 \le-\frac{110\,261\,913}{10^{12}}\Prob(B=1)
 \le-10^{-4}\Prob(B=1),
\]
which is~\eqref{eq:compare}.
\end{proof}

\section{Verification of the certificates}\label{sec:verification}

To verify \cref{cl:seven,cl:six}, we check~\eqref{eq:seven} and~\eqref{eq:six}
on one representative of each isomorphism class. The supplement contains
the integer tables, lists of representatives, two verification programs and
instructions for running them. The command \texttt{python check.py} runs both
programs and compares their bounds on every host. It requires Python 3.10
or later, with assertions enabled, and NumPy.

\subsection{Enumeration of the hosts}
Only for the certificate files, number the positions from zero and encode
the colors $1,4,2,5,3,6$ by $0,1,2,3,4,5$, respectively. Under this map,
the edges in~\eqref{eq:S} become $\{5,i,i+1\}$ and $\{i,i+1,i+3\}$ for
$i\in\mathbb Z/5\mathbb Z$. All color words and their orderings below use
these codes.
The bit for a triple $i<j<k$ has index $\binom k3+\binom j2+i$.
The \emph{mask} of a graph is the sum of the corresponding powers of two.
When restricting to a list of positions, relabel them in the given order.

For uncolored hosts on three positions the masks are $0$ and $1$.
For $4\le m\le7$, the file
\texttt{seven/graphs\_m.csv} lists one representative of each isomorphism
class. To check completeness, extend each representative of order $m-1$
by one vertex. A proposed link $L$ is legal precisely when
\[
 e_L(A)+\ind_{\{A\text{ is an old edge}\}}\le2
 \qquad\text{for every triple $A$ of old vertices},
\]
where $e_L(A)$ counts the pairs of $L$ in $A$. Indeed, this counts all edges
on $A$ together with the new vertex. The program checks that every legal
extension is a relabeling of a listed graph. The minimum masks under all
permutations distinguish the listed orbits.

A second count checks the number of labeled hosts on seven positions.
For each subset $A$ of the twenty triples on six positions, let $f(A)$
count the legal graphs with edge set contained in $A$. Sum the indicators
of legality over all submasks to compute $f$. A link $L$ must be triangle-free.
For such a link the old edges must belong to
$A_L=\{T:|T|=3,\ e_L(T)\le1\}$. Thus the number of labeled hosts is
\[
 \sum_{L\ \mathrm{triangle\mbox{-}free}}f(A_L)
 =35\,333\,735
 =\sum_U\frac{7!}{|\Aut(U)|},
\]
where the last sum runs over the listed representatives on seven positions.

For colored hosts we also account for the symmetries of $S_6$.
Testing the $6!$ permutations against~\eqref{eq:S} gives $|\Gm|=60$.
Represent a coloring by its word $c$ in position order. Up to position
permutations and the action of $\Gm$, there are $17$ lexicographically
least words. For each such $c$, take the least graph mask under all
permutations $p$ for which $(c_{p(i)})_i$ is in the $\Gm$-orbit of $c$.
These are exactly the position permutations that preserve the coloring up
to a symmetry of $S_6$. The program checks that the orbits cover all $33\,652$
legal labeled graphs for each word. \Cref{tab:counts} summarizes the counts.

\begin{table}[htbp]
\centering
\caption{Numbers of hosts. The last row counts graph--coloring pairs.}\label{tab:counts}
\begin{tabular}{@{}lrr@{}}
\toprule
Positions & Labeled & Representatives\\
\midrule
Four & $11$ & $3$\\
Five & $253$ & $11$\\
Six & $33\,652$ & $106$\\
Seven & $35\,333\,735$ & $8\,157$\\
Six, colored & $1\,570\,067\,712$ & $41\,322$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Order of the coefficients}
Each coefficient file lists integers in units of $10^{-6}$. Read the
multipliers first, in the order of the linear terms, and check that each
is nonnegative. Then read the vector coordinates in order of root size,
root type, flag and coordinate.

For the seven-position certificates, use mask $0$ for the one-position
root, masks $0,1$ in that order for
three positions, and the order in \texttt{graphs\_5.csv} for five positions.
Put the labeled root first. Order its flags by the least mask under
permutations of the extra positions alone. If there are $d$ flags for
a root, each receives a vector of dimension $\min(8,d)$.
The respective numbers of flags are $5$, $95+47$ and $1\,783$.
Each file in \cref{tab:seven} therefore contains
$5^2+8(95+47+1\,783)=15\,425$ coordinates after its $6$, $6$ or $7$ multipliers.

For the six-position certificate, choose the least pair (color word, mask)
under permutations of the root
and simultaneous color permutations in $\Gm$. Order these representatives
lexicographically. With the root labels and colors fixed, use the least pair
(extra color word, full mask) under permutations of the extra positions.
In this order, read eight coordinates for each flag containing a defect.
The other vectors are zero and are omitted. For root sizes $0,2,4$ there
are $1,2,30$ types and $50,370,4\,399$ stored vectors, respectively.
Thus \texttt{six/colors.csv} contains
$250+8(50+370+4\,399)=38\,802$ integers.

The order of the first $226$ multipliers in this file is determined by
the types in~\eqref{eq:recolor}. Put the marked position $z$ first and the
other three positions of $A$ in increasing order. Write $g_4$ for the
four-bit mask in this order. Append the proposed color $a$ to the four
colors to obtain $b_0,\ldots,b_4$. Encode the result by
\[
 g_4+16\sum_{i=0}^4 6^i b_i .
\]
From the $41\,322$ representatives collect the codes with a defect on $A$,
$a\ne c_z$ and $\Delta_a\ne0$. Scan the $3\,451$ distinct codes in increasing
order. Each time a new type occurs, give its entire orbit the next index.
The orbit uses all six permutations of the unmarked positions and all $60$
color permutations in $\Gm$. These orbits cover the $63\,900$ legal marked
patterns with a defect and $a\ne c_z$. The restriction $\Delta_a\ne0$ serves
only to order the types. The divisor in~\eqref{eq:recolor} stays $60$.

\subsection{Exact evaluation}
We evaluate the linear terms in~\eqref{eq:seven} and~\eqref{eq:six} as
in \cref{sec:first,sec:second}. For the flag products in~\eqref{eq:phi},
choose a root and split its complement into two unordered sets of size $t$.
For $m=k+2t$ there are
\begin{equation}\label{eq:splits}
 N_{m,k}=\frac12\binom mk\binom{2t}t
\end{equation}
choices. In order of increasing $k$, the counts are $70,105,21$ for seven
positions and $10,45,15$ for six. For each choice let $\mathcal I$ be the
set of identifications with the root representative. With $y=10^6Y$ the
contribution of this choice to~\eqref{eq:phi} is
\begin{equation}\label{eq:exact}
 \frac{1}{10^{12} N_{m,k}|\mathcal I|}
 \sum_{\iota\in\mathcal I}
       \langle y(F_1^\iota),y(F_2^\iota)\rangle .
\end{equation}
The programs in \texttt{audit/} sum over all identifications in~\eqref{eq:exact}.
The other programs choose one identification and compose it with every
automorphism of the representative. This lists every identification exactly once.

\begin{table}[htbp]
\centering
\caption{Exact maxima in~\eqref{eq:seven} and~\eqref{eq:six}. The last row
uses hosts with a defect. Its maximizing color word is $001234$.}\label{tab:maxima}
\begin{tabular}{@{}lrr@{}}
\toprule
File & Exact maximum & A maximizing mask\\
\midrule
\texttt{upper}&$420293101172573/4515000000000000$ & $7986013056$\\
\texttt{lower}&$2518468821391277/27090000000000000$ & $17636641792$\\
\texttt{miss3}&$1259948232707467/13545000000000000$ & $13118668800$\\
\texttt{colors}&$-15557267483/141093750000000$ & $57824$\\
\bottomrule
\end{tabular}
\end{table}

\Cref{tab:maxima} gives the largest left sides using rational arithmetic.
Of the colored representatives, $144$ have no defect and give zero.
The other $41\,178$ give strictly negative values.
As a second check, both implementations round summands \emph{up} to multiples
of $10^{-12}$. Their upper bounds agree on all $3\cdot8\,157+41\,322=65\,793$
rows. The largest bounds are those in \cref{tab:seven} and~\eqref{eq:six}.
\Cref{lem:positive} applies to the exact products before rounding.

In the direct check on seven positions, $|y_j|\le10^6$ for each coordinate.
The number of identifications divides $k!$, and each $N_{7,k}k!$ in~\eqref{eq:splits}
divides $2520$. With denominator $2520\cdot10^{12}$, the absolute value of the
combined numerator for the three flag products is at most
$3\cdot2520\cdot8\cdot10^{12}<2^{63}$. The remaining calculations use
arbitrary-precision fractions. The direct check on six positions uses
arbitrary-precision integers throughout. The supplement gives the bounds
for the other implementations.

To find the certificates, we represented each positive semidefinite matrix by vectors of dimension
at most eight. With nonnegative multipliers, we minimized a smooth approximation
to the largest left side over all hosts. In the colored case we set the vector
of each flag without a defect to zero, forcing equality on every such host.
We rounded the parameters to multiples of $10^{-6}$. Only the subsequent
integer checks enter the proof.

\section*{Declaration on the use of AI}
The authors used generative AI tools to assist in discussing proof strategies, checking proofs, and improving exposition.


\begin{thebibliography}{99}
\raggedright

\bibitem{BCLsurvey}
J.~Balogh, F.~C.~Clemen and B.~Lidick\'y,
Hypergraph Tur\'an problems in $\ell_2$-norm,
in \emph{Surveys in Combinatorics 2022}, London Math. Soc. Lecture Note Ser. \textbf{481},
Cambridge University Press, 2022, 21--63.
\doi{10.1017/9781009093927.003}. \arxiv{2108.10406}.

\bibitem{BCLtetra}
J.~Balogh, F.~C.~Clemen and B.~Lidick\'y,
Solving Tur\'an's tetrahedron problem for the $\ell_2$-norm,
\emph{J. Lond. Math. Soc.} (2) \textbf{106} (2022), 60--84.
\doi{10.1112/jlms.12568}.

\bibitem{BLPV}
J.~Balogh, B.~Lidick\'y, F.~Pfender and J.~Volec,
The Tur\'an density of $K_4^-$ is $2/7$,
preprint, 2026. \hexref{2612.00285v2}.

\bibitem{BDHLZ}
L.~Bodn\'ar, J.~Deng, J.~Hou, X.~Liu and H.~Zhao,
Tur\'an density of tight cycles minus one edge in the $\ell_2$-norm,
preprint, 2025. \arxiv{2507.00812}.

\bibitem{DLPV}
M.~Dvo\v r\'ak, B.~Lidick\'y, F.~Pfender and J.~Volec,
The codegree-squared density of tight cycles,
preprint, 2026. \arxiv{2612.00820}.

\bibitem{FF}
P.~Frankl and Z.~F\"uredi,
An exact result for $3$-graphs,
\emph{Discrete Math.} \textbf{50} (1984), 323--328.
\doi{10.1016/0012-365X(84)90058-X}.

\bibitem{JPY}
G.~Jeong, S.~Park and H.~Yang,
The Tur\'an density of $K_4^-$,
preprint, 2026. \hexref{2612.01018v1}.

\bibitem{LV}
B.~Lidick\'y and J.~Volec,
Solving large SDPs from flag algebra problems,
preprint, 2026. \arxiv{2610.33850}.

\bibitem{Raz}
A.~A.~Razborov,
Flag algebras,
\emph{J. Symbolic Logic} \textbf{72} (2007), 1239--1282.
\doi{10.2178/jsl/1203350785}.

\bibitem{Wang}
R.~Wang,
The Tur\'an density of $K_5^{(4)}$ is $11/16$,
preprint, 2026. \hexref{2612.09073v2}.

\end{thebibliography}
\end{document}